\documentclass[10pt,a4paper,leqno]{amsart}
\usepackage{amsmath,amssymb,mathtools,microtype}
\usepackage[textwidth=160mm,textheight=249mm,centering]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\allowdisplaybreaks
\newcommand{\E}{\mathbf E}
\newcommand{\M}{\mathrm{Maj}}
\newcommand{\ind}{\mathbf 1}
\DeclareMathOperator{\supp}{supp}
\title[Secret sharing near majority]{Robust superpolynomial coalition entropy for secret sharing near majority}
\author{Eren Ercan}
\thanks{\href{mailto:eren321@gmail.com}{\texttt{eren321@gmail.com}}}
\date{2 January 2027}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Robust superpolynomial coalition entropy for secret sharing near majority}}
\begin{document}
\begin{abstract}
We construct self-dual cyclic access rules on $n$ parties which agree with majority up to a vanishing error even on every affine subspace of dimension at least $12k\log_2(en/k)$ for $k=\lfloor n/(\log_2 n)^2\rfloor$. After arbitrary changes on as many as $2^{n-o(n)}$ coalitions preserving monotonicity, every positive-density group still has superpolynomial joint share entropy per secret bit and scalar span programs still require $2^{n/2-o(n)}$ rows. For each fixed $0<\eta<1/2$ and all sufficiently large odd $n$, we construct a cyclically invariant self-dual access structure differing from majority on an exponentially small fraction of each size layer. Given the shares of any group, the joint conditional entropy of $a$ further shares is bounded below by a sum of worst maximum-share ratios times the secret entropy, provided the two groups together have size at most $(1/2-\eta)n$. The sum runs from order one to order $a$, with the order capped at a positive fraction of $n$. It grows superpolynomially in $a$ by a theorem of B{\l}asiok and coauthors. The bound holds separately at every secret value and has a version for imperfect schemes with a conditional entropy gap. The same access structures admit a separation between scalar linear and unrestricted sharing. On infinitely many orders we can impose triple transitivity. For every fixed access structure we also prove a strong converse for simultaneous storage with side information. Outside the conditional entropy region, the probability of meeting all storage limits decays exponentially in the secret length.
\end{abstract}
\maketitle

\section{The cost of a group of shares}
Write $N=[n]$. An access structure is an increasing Boolean function $f$ on subsets of $N$, with $f(\varnothing)=0$ and $f(N)=1$. Call $A$ qualified if $f(A)=1$. Write $X_A=(X_i:i\in A)$. A perfect scheme consists of discrete variables $S,X_1,\ldots,X_n$ with $0<H(S)<\infty$ and
\[
                  H(S\mid X_A)=(1-f(A))H(S).
\]
Entropies and unmarked logarithms use base two. Put
\[
 \sigma(f)=\inf_{\rm perfect}\max_i\frac{H(X_i)}{H(S)},\qquad
 \sigma_j=\max_{f\ {\rm on}\ [j]}\sigma(f),\qquad
 F_k(a)=\sum_{j=1}^{a}\sigma_{\min(j,k)}.
\]
The infimum permits arbitrary secret lengths and nonlinear schemes. Finite alphabets give the same infimum. Indeed, write $c$ for the finite-alphabet optimum for $f$. The gap inequality of Peng \cite[Theorem 5.1 and Corollary 1.2]{Peng} gives $\max_i H(X_i)\ge c\Delta_f$ on finite variables, with $\Delta_f$ defined in \eqref{gap}. For a discrete perfect scheme with finite individual entropies, merge the tails of all alphabets into single symbols and let the retained finite sets increase to their supports. Every joint entropy converges by monotone refinement, so the gaps converge to $H(S)$. An infinite individual entropy makes the lower bound immediate. We have $\sigma_1=1$. Adding irrelevant parties shows that $\sigma_j$ is nondecreasing. Thus for $a\ge k$ the last $a-k+1$ summands of $F_k(a)$ equal $\sigma_k$.

For odd $n$ let $\M(A)=\ind_{\{|A|>n/2\}}$. Write
\[
 D(f)=\max_{0\le u\le n}
 \frac{\#\{A:|A|=u,\ f(A)\ne\M(A)\}}{\binom nu}.
\]
This controls disagreement under \emph{every} exchangeable law on coalitions. Self-duality means $f(A)=1-f(N\setminus A)$.

\begin{theorem}[Conditional entropy near majority]\label{main}
Let $n$ be sufficiently large and odd, and
\[
 4\lceil\log n\rceil\le k\le n/4096,\qquad
 m=\lfloor(n-k)/2\rfloor,\quad b=m-128k+1,\quad L=k\log(en/k).
\]
Let $G$ be a permutation group on $N$ of order at most $n^3$ in which each nonidentity element fixes at most two points. There exists a $G$-invariant self-dual $f$ agreeing with majority outside layers $m,\ldots,n-m$, with $D(f)\le 2^{-3L}$, having the following properties.
\begin{enumerate}
\item For every perfect scheme, every disjoint $P,A$ with $1\le |A|$ and $|P|+|A|\le b$, and every $s$ of positive probability,
\begin{equation}\label{profile}
 H(X_A\mid X_P,S=s)=H(X_A\mid X_P)
      \ \ge\ F_k(|A|)\log|\supp S|.
\end{equation}
At most $j-1$ of the shares outside any fixed $P$ have conditional entropy given $X_P$ less than $\sigma_j\log|\supp S|$, for $1\le j\le k$ and $|P|\le b-1$.
\item For arbitrary jointly distributed finite variables, define
\begin{equation}\label{gap}
 \Delta_f=\min_{f(U)=0}H(S\mid X_U)-\max_{f(V)=1}H(S\mid X_V).
\end{equation}
For the same $P,A$,
\begin{equation}\label{gapineq}
 H(X_A\mid X_P)\ \ge\ F_k(|A|)\max(0,\Delta_f).
\end{equation}
The difference of extrema can be replaced by a fixed weighted difference of averages, as in Theorem~\ref{linear}.
\item The same $f$ can require at least $2^{(n-4L)/2-O(\log n)}$ rows in every monotone span program over every field.
\end{enumerate}
\end{theorem}

For an infinite secret alphabet the right side of \eqref{profile} is infinite. Conditioning on $X_P$ is in Shannon's sense, averaged over its values. The assertion at a fixed secret value needs no such average over the secret.

\begin{cor}[All group sizes on a single access structure]\label{all}
Fix $0<\eta<1/2$. For all sufficiently large odd $n$, a cyclically invariant self-dual rule has $D(f)\le 2^{-c_\eta n}$ for some $c_\eta>0$, and in every perfect scheme, uniformly for $a=|A|\to\infty$ and $a+|P|\le(1/2-\eta)n$ with $A\cap P=\varnothing$,
\[
 \frac{H(X_A\mid X_P)}{\log|\supp S|}
       \ \ge\ a\,a^{(1/2-o(1))\log\log a}
\]
for finite secret alphabets. The entropy of any independent random seed used by a deterministic dealer is at least
$n\,n^{(1/2-o(1))\log\log n}\log|\supp S|$.
For $n=2^r+1$ we may instead require the rule to be triply transitive.
\end{cor}
\begin{proof}
Take $k=\lfloor c n\rfloor$ with $0<c<\min(1/4096,\eta/130)$. At least half of the indices in $F_k(a)$ have $\min(j,k)\ge c'a$ for a constant $c'>0$. Apply B{\l}asiok, Champion, Cini, Lou and Malavolta \cite[Theorem 1]{BCCLM} to $\sigma_{\lfloor c'a\rfloor}$. The explicit finite factor in Theorem~\ref{main} keeps track of the sum before passing to asymptotic notation. The dealer bound follows by taking $P=\varnothing$, $a=b$ and fixing the secret, since any function of the seed has entropy at most its entropy. Cyclic translations have no nontrivial fixed points. On the projective line over $\mathbb F_{2^r}$ the fractional linear group acts sharply transitively on ordered triples of distinct points, by sending a triple to $(\infty,0,1)$. Its order is $n(n-1)(n-2)$.
\end{proof}

In a finite model with leakage at most $\epsilon H(S)$ on each unqualified set and residual uncertainty at most $\delta H(S)$ on each qualified set, the gap in \eqref{gapineq} is at least $(1-\epsilon-\delta)H(S)$. This applies along sequences of different access structures. Large dealer randomness follows from joint entropy. Adding the lengths of separately stored shares would miss possible dependence among them.

\subsection{Relation to previous bounds}
Csirmaz \cite{Csi} established the classical lower bound on one share and the limitation of Shannon inequalities. Williamson \cite{Will} obtained the linear order for the maximum and quadratic order for the sum, including constants $n/6+1/2$ and $n^2/9+2n/3$ on multiples of three of size at least nine. Peng and Wu \cite[Theorem 1.5]{PW} proved linear ceilings for fixed-depth projected copy histories. B{\l}asiok et al.\ \cite{BCCLM} have since given a superpolynomial lower bound for the unrestricted maximum. Their stated theorem is the input for the exponent in Corollary~\ref{all}. The transfer of the entire sequence $(\sigma_j)$ in Theorem~\ref{main} is independent of any particular estimate for it.

Peng \cite[Theorem 5.1 and Corollary 5.2]{Peng} identifies the single-structure gap constant and provides an unconditional linear certificate. Lasri \cite[Sections 5--6]{Lasri} uses weighted inequalities and random orders of exposure in the study of dual complexity. Here the access rule simultaneously contains a prescribed restriction on each small set, with the ability to include any specified earlier observations in the conditioning set. This gives one inequality for the \emph{joint} entropy of every group, with a separate worst-case input at each step. Section~\ref{sec:linear} relates the procedure to conditional Ingleton inequalities. Section~\ref{sec:models} distinguishes the scalar, one-bit and amortized comparisons. The perturbation theorem and the affine subspace assertion appear in Section~\ref{sec:stable}.

\section{Prescribing restrictions near the middle layer}

The point of the construction is the quantifier on $P$. A restriction on $B$ alone would force a large share in $B$. To sum such estimates we must keep forcing a large share \emph{after} conditioning on the preceding shares in an order which may depend on the law.

\begin{lemma}[Simultaneous restrictions]\label{packing}
Use the parameters of Theorem~\ref{main}. For every nonempty $B\subseteq N$ of size at most $k$, prescribe any increasing Boolean function $g_B$ on $B$. There are at least
\[
                     2^{\lfloor 2^{n-4L}/n^5\rfloor}
\]
distinct $G$-invariant self-dual increasing rules $f$ with the layer and disagreement bounds of Theorem~\ref{main}, all satisfying the following condition. For every such $B$ and every $P\subseteq N\setminus B$ with $|P|<b$, there is a set $C$ of size $m$ such that
\begin{equation}\label{restriction}
 P\subseteq C\subseteq N\setminus B,\qquad
 f(C\cup J)=g_B(J)\quad\text{for all }J\subseteq B.
\end{equation}
\end{lemma}

\begin{proof}
Identify sets with words in the Hamming cube. Let $K$ consist of $G$ and its compositions with complementation. Put $q=4k$, $r=128k$ and $V_s=\sum_{j\le s}\binom nj$. We use
\[
 V_{ak}\le (en/(ak))^{ak}\le 2^{aL}\quad (a=1,4,8).
\]
Call a word good if it is farther than $q$ from each of its nonidentity images under $K$.

\emph{Good completions.}
It suffices to consider $|P|=m-r$, since smaller $P$ can be enlarged outside $B$. Take $C=P\cup R$ for $R$ a uniform $r$-subset of $U=N\setminus(P\cup B)$, where $u=|U|\ge n/3$. For each nonidentity $\gamma\in K$ the mean of $d(C,\gamma C)$ is at least $(u-2)r/u$. Indeed inspect coordinates in $U$ moved by the underlying permutation. If the compared coordinate is fixed by the prescription outside $U$, the mismatch probability is at least $r/u$ for either sign. For two distinct coordinates in $U$ the two probabilities are
\[
             \frac{2r(u-r)}{u(u-1)},\qquad
             1-\frac{2r(u-r)}{u(u-1)},
\]
both at least $r/u$ since $r/u\le 3/32$ for large $n$ (using $u\ge n/3$). Complementation alone gives distance $n$.

Sample $R$ without replacement. Exchanging one selected and one unselected entry changes the distance by at most four. For each exposure step, coupling two possible next entries by transposing them in the rest of the permutation gives a conditional range of length at most four for the next martingale value. The bounded-difference inequality in range form therefore gives
\[
 \Pr\{d(C,\gamma C)\le q\}
 \le \exp\{-2((1-2/u)r-q)^2/(16r)\}\le e^{-r/16}.
\]
After a union bound over at most $2n^3$ images at least half the completions are good. The same proof on the whole cube, choosing a uniform subset of size $\lfloor n/2\rfloor$ and using mean at least $(n-2)(n-1)/(2n)$, gives a proportion $1-o(1)$ of good words on that layer.

\emph{Sparse selection.}
Independently mark every $m$-set with probability $p=2^{-16L}$. Give each marked set an independent uniform label from the list of nonempty subsets of $N$ of size at most $k$. Retain a marked good word only if no other marked word lies within distance $q$ of its $K$-orbit. For a good candidate completion the probability of retention with the prescribed label $B$ is at least
\[
                p(1-|K|V_q p)/V_k\ge 2^{-17L}/2 .
\]
For a fixed demand $(P,B)$ greedily choose completions whose orbits have pairwise distance greater than $2q$. The number chosen is at least
\[
 \frac{\binom ur}{2|K|V_{2q}}\ \ge\
             \frac{(n/(384k))^{128k}}{4n^3 2^{8L}} .
\]
The retention and label events on this subcollection are independent because their sets of input words are disjoint. Thus the probability of missing this demand is at most
\[
 \exp\left\{-\frac{(n/(384k))^{128k}}{8n^3 2^{25L}}\right\}.
\]
For $x\ge4096$, $128\log(x/384)-25\log(ex)>90$ by evaluation at the left endpoint and monotonicity. Hence the preceding estimate is $o(4^{-n})$. A union bound covers all demands. By Markov's inequality we may at the same time have at most $2p2^n$ marked words.

\emph{Completion to a self-dual function.}
For each retained $C$ with label $B$ disjoint from $C$, prescribe \eqref{restriction} on $[C,C\cup B]$. Ignore labels meeting $C$. Copy the prescription by $G$ and reverse its Boolean values on complementary words. These intervals lie in the layers $[m,n-m]$. Between different oriented copies there can be no comparable words. Indeed their centers have distance greater than $4k$, every word has distance at most $k$ from its center, and comparable words in the strip have distance at most $n-2m\le k+1$. Within each interval the values are increasing. Close prescribed ones upwards and zeros downwards. These closures are disjoint and complementary under the involution. On the rest take majority. This defines a self-dual monotone $G$-invariant extension.

Only sets within distance $k+(n-2m)\le 4k$ of an oriented center can disagree with majority. For each layer in the strip,
\[
 \binom nu\ge\binom nm\ge 2^{n-2k-2}/(n+1)
\]
by comparison with the middle binomial coefficient using adjacent ratios at least $1/2$. The fraction within these neighborhoods on any such layer is at most
\[
       2p2^n |K|V_{4k}\,(n+1)2^{-n+2k+2}\le 2^{-8L}
\]
for large $n$.

\emph{Free choices.}
On layer $\lfloor n/2\rfloor$ keep the good words outside those neighborhoods. Greedy selection with orbit distance greater than $4k$ gives at least
$\binom n{\lfloor n/2\rfloor}/(2|K|V_{4k})$ choices of centers.
Using the sharper $V_{4k}\le 2^{4L-8k}$, this is at least $J=\lfloor 2^{n-4L}/n^5\rfloor$. Before closing the original prescription, assign a free bit at each of $J$ centers, the same bit on its $G$-orbit and the opposite bit on its complements. The incomparability argument still applies. A changed value at a lower middle point changes majority only at that point and its complementary upper middle point, with their translates. The additional fraction is at most $J|K|/\binom n{\lfloor n/2\rfloor}$. This proves the count and the bound $2^{-3L}$.
\end{proof}

\section{Summing conditional entropy bounds}\label{sec:linear}
Choose for $g_B$ a relabelled maximizer of $\sigma_{|B|}$. All further statements apply to every extension in Lemma~\ref{packing} unless otherwise specified.

\begin{proof}[Proof of Theorem~\ref{main}, part 1]
We first record a conditioning point. If $C$ is as in \eqref{restriction}, then $C$ is unqualified. At each value $x$ of $X_C$ of positive probability, the conditional variables on $B$ form a perfect scheme for $g_B$ with unchanged secret law. We need a conclusion about the maximum of \emph{averaged} entropies. To see this directly, take finitely many such values with rational frequencies approximating their probabilities. At each position of this list take an independent conditional scheme and concatenate both secrets and shares. The joint vector of per-secret share costs is the rational average. Its largest entry is at least $\sigma_{|B|}$. Pass first to arbitrary finite weights, then to the full law of $X_C$ by normalized truncation. If a coordinate diverges the conclusion is automatic. We obtain
\begin{equation}\label{local}
 \max_{i\in B}H(X_i\mid X_P)\ge
 \max_{i\in B}H(X_i\mid X_C)\ge \sigma_{|B|}H(S).
\end{equation}
Change the secret prior to uniform on an arbitrary finite subset of its support, retaining the conditional share laws. Privacy and recovery persist. For every $i$ the joint law on $P\cup\{i\}$ is unchanged since its size is at most $b<m$. Thus $H(S)$ in the outside inequality can be replaced by $\log|\supp S|$, including by exhaustion. Choosing $B$ among any $j$ allegedly small shares proves the order-statistic assertion.

With $j$ elements of $A$ yet unused, take $B$ of size $\min(j,k)$ among them, and enlarge the current conditioning set by an index attaining the left maximum in \eqref{local}. This is possible until all of $A$ is exhausted, since the conditioning size before the last step is at most $b-1$. The conditional chain rule gives the sum $F_k$. The entire set $A\cup P$ is unqualified, giving the asserted equality at each secret value.
\end{proof}

\begin{theorem}[One linear inequality per pair of groups]\label{linear}
For each $P,A$ in Theorem~\ref{main} there are probability laws $\lambda$ on unqualified sets and $\mu$ on qualified sets, supported on supersets of $P$ in the strip $[m,n-m]$, such that for all finite jointly distributed variables
\begin{equation}\label{signed}
  F_k(|A|)\left(\sum_U\lambda_U H(S\mid X_U)
                -\sum_V\mu_V H(S\mid X_V)\right)
                     \le H(X_A\mid X_P).
\end{equation}
The paired terms can be taken with $U\triangle V$ contained in $A$ and of size at most $k$. The weights are independent of the joint law.
\end{theorem}
\begin{proof}
Use the single-structure inequality of Peng \cite[Corollary 5.2]{Peng}. On $B$ there are probability distributions $\alpha,\beta$ on its unqualified and qualified sets and $\pi$ on its parties for which
\[
 \sigma_{|B|}\left(\sum_D\alpha_D H(S\mid X_D)
             -\sum_E\beta_E H(S\mid X_E)\right)
              \le\sum_{i\in B}\pi_i H(X_i).
\]
Here the coefficient is $\sigma_{|B|}$ by the choice of $g_B$ and \cite[Corollary 1.2]{Peng}. For clarity, this use of separation follows from the gap theorem \cite[Theorem 5.1]{Peng}. Map the almost-entropic cone to the array of all differences
$\sigma_{|B|}(h(S\mid D)-h(S\mid E))-h(i)$. The image is a convex cone disjoint from the open positive orthant by that theorem. A separating functional has nonnegative coefficients with positive sum. Normalize and take its three marginals. This step explains why the averaging law for choosing $i$ can be fixed in advance.

At a state with conditioning set $R$ consisting of $P$ and all previously chosen indices, let $B$ be the first $\min(j,k)$ unused indices of $A$ in a fixed ordering. Choose a witness $C\supseteq R$ to \eqref{restriction}. Apply the inequality on every fiber of $X_C$, then average. The sets on the left become $C\cup D,C\cup E$. The right side increases on replacing $X_C$ by $X_R$ in each conditioning argument. Draw $i$ according to $\pi$ and pass to $R\cup\{i\}$.

Add the expected inequalities along this walk. For every realized path the sum of the successive conditional entropies is $H(X_A\mid X_P)$, so the expected sum is the same. The left side has mass $F_k(|A|)$ on each sign. Normalizing gives the two distributions. Couple each pair of terms within its step. Both use the same $C$ and differ only inside $B$. This proves \eqref{signed}. Bounding the difference below by \eqref{gap} proves part 2 of Theorem~\ref{main}.
\end{proof}

\subsection{Quantitative meaning of the certificate}
Suppose privacy and recovery are measured only in average on the two laws in \eqref{signed}. Write
\[
 \epsilon_\lambda=\sum_U\lambda_U I(S;X_U)/H(S),\qquad
 \delta_\mu=\sum_V\mu_V H(S\mid X_V)/H(S).
\]
Then $H(X_A\mid X_P)/H(S)\ge F_k(|A|)(1-\epsilon_\lambda-\delta_\mu)$. This uses two prescribed averages even if a worst-set gap has vanished. The distributions may depend on $A,P$. They can be pushed to every translate, or averaged over a stabilizer, without changing the conclusion.

The entropy comparison also has a pointwise form, which we use in Section~\ref{storage} to control concentration of the shares.

\subsection{Where non-Shannon information enters}
A conditional entropy inequality survives conditioning on a common variable by applying it in each fiber. For example, the conditional Ingleton computations in \cite[Theorems 12, 14 and 18]{Erc} use the four-variable expression
\[
 J=I(a;b\mid c)+I(a;b\mid d)+I(c;d)-I(a;b).
\]
In particular a signed bound on $-J$ with a sum of information terms on the right can be included at any state by appending $X_C$ to every conditioning set. The same fiber operation here is followed by a probability-weighted chain rule, which converts many single-share costs into one joint cost. No four-variable estimate is needed for the superpolynomial input. In fact the fixed-depth barrier gives a quantitative restriction on any such derivation.

\begin{cor}[Copy depth of a local certificate]\label{depth}
Take $k=\lfloor cn\rfloor$ as in Corollary~\ref{all}, $P=\varnothing$ and $|A|=k$. If the intersection of the separately projected copy-history relaxations of depth at most $d$ in \cite[Theorem 1.5]{PW} implies \eqref{signed} under the perfect sharing equations, then
\[
 d\ge \left(\frac{1}{2\log 6}-o(1)\right)\log n\log\log n .
\]
\end{cor}
\begin{proof}
The common feasible root of Peng and Wu has secret entropy one and every singleton cost at most $6^d n$, since for $d\ge1$ the multiplier is $2^d(5\cdot3^{d-1}+1)/2$. Its cost on $A$ is at most $|A|6^d n$ by subadditivity. Each gap in \eqref{signed} equals one. Thus $6^d n\ge F_k(k)/k\ge \sigma_{\lfloor k/2\rfloor}/2$. Use \cite[Theorem 1]{BCCLM} and take logarithms.
\end{proof}

For comparison, Mergen \cite[abstract]{Merg} reports a common root with binary depth-$d$ cost $(2\cdot3^d-2^d)n-(3^d-2^d)$. Substituting that bound in the same argument gives the stronger coefficient $1/(2\log 3)$ in place of $1/(2\log 6)$. These comparisons concern the depth of separately projected histories.

\section{A strong converse for simultaneous storage}\label{storage}

The distinction between the entropy of one share and the information needed to store several shares is useful even on a fixed access structure. We give two forms of the converse. The first uses the particular weights of Theorem~\ref{linear}. The second describes the entire region for an arbitrary rule. Variables in this section have finite alphabets.

\begin{prop}[Pointwise form and conditional moments]\label{mom}
In \eqref{signed} write $F=F_k(|A|)$. For any conditional probability tables $q(x_A\mid x_P)$ and $d_V(s\mid x_V)$ there are conditional probability tables $r_U(s\mid x_U)$ satisfying, pointwise,
\begin{equation}\label{dual}
 q(x_A\mid x_P)^{1/F}\prod_V d_V(s\mid x_V)^{\mu_V}
                 \le \prod_U r_U(s\mid x_U)^{\lambda_U}.
\end{equation}
Products use only positive weights. For a perfect scheme with $M$ possible secret values, let $p$ denote the conditional law of $X_A$ given $X_P$. Then at every secret value
\begin{equation}\label{moment}
 \E[p(X_A\mid X_P)^{1/F}\mid S=s]\le M^{-1},\qquad
 \Pr\{X_A\in\mathcal L(X_P)\mid S=s\}\le L^{1/F}/M
\end{equation}
for any lists of size at most $L$. In particular the conditional R\'enyi entropy in the averaged power-sum convention, $-F\log\E[p(X_A\mid X_P)^{1/F}]$, is at least $F\log M$.
\end{prop}
\begin{proof}
We give the conditional version of the prediction argument in \cite[Theorem 20]{Erc}, related to functional and entropic duality \cite{LCCV}. Restrict attention to outcomes where the left side of \eqref{dual} is positive. If none exist there is nothing to show. Take the logarithm of the left side divided by the right. Minimize its maximum over outcomes by choosing the $r_U$, first with all entries at least $\epsilon/M$ on a secret alphabet of size $M$, $0<\epsilon<1$. By convex minimax on compact sets this equals the maximum over laws of outcomes of the minimum expected log ratio. Indeed the expectation is linear in the law and convex continuous in the tables. For any such law use its true conditional tables mixed with weight $\epsilon$ of the uniform law. The expected log ratio is at most
\[
 -H(X_A\mid X_P)/F-\sum_V\mu_V H(S\mid X_V)
 +\sum_U\lambda_U H(S\mid X_U)-\log(1-\epsilon).
\]
Apply \eqref{signed}, take a convergent subsequence as $\epsilon\downarrow0$, and pass to products. Conversely, taking true input tables and expected logarithms in \eqref{dual} recovers \eqref{signed}.

Use a uniform prior on the support, as in the proof of \eqref{local}, and take the $d_V$ to be the reconstruction tables. The arithmetic mean bounds the geometric mean on the right. Its expectation is $1/M$ by independence on each $U$. Take $q=p$ or take $q$ uniform on each nonempty list, arbitrary on empty lists. Since $P\cup A$ is unqualified, the resulting expectations on the left are unchanged at each fixed secret value. This proves \eqref{moment}.
\end{proof}

Now fix any rule $f$ and finitely many pairs $(A_i,P_i)$ of disjoint groups. The sets for different pairs can overlap arbitrarily. A list $\mathcal L_i(x_{P_i})$ of possible $x_{A_i}$ describes a storage limit with side information $x_{P_i}$. One needs only the index in the list when the value belongs to it. For a uniform $\ell$-bit secret put
\[
 p_\ell(R)=\sup\Pr\{X_{A_i}\in\mathcal L_i(X_{P_i})\ \text{for all }i\},
 \qquad |\mathcal L_i(x_{P_i})|\le 2^{\ell R_i}.
\]
The supremum is over perfect schemes and lists. Let $\mathcal R$ be the closed upward hull of all vectors
$(H(X_{A_i}\mid X_{P_i})/H(S))_i$ of perfect schemes. Equivalently, by Peng \cite[Theorem 1.1]{Peng}, use $(h(A_i\mid P_i))_i$ for all almost-entropic vectors $h$ with $h(S)=1$ and $h(S\mid U)=1-f(U)$. Here almost-entropic means a limit of entropy vectors. This set of normalized vectors before projection is convex. The closure in the definition avoids any boundedness requirement on unobserved coordinates.

\begin{theorem}[Simultaneous storage threshold]\label{strong}
For every $R\ge0$ define
\[
 t(R)=\sup\big(\{0\}\cup\{t\in(0,1]: R/t\in\mathcal R\}\big).
\]
Then for every $\ell$,
\begin{equation}\label{strongineq}
                 p_\ell(R)\le 2^{-\ell(1-t(R))}.
\end{equation}
In particular $R\notin\mathcal R$ forces exponential decay. If $R\in\mathcal R$, for each $\delta>0$ and all sufficiently large $\ell$ we have
$p_\ell(R+\delta\mathbf 1)\ge1-2^{-\ell\delta/4}$. If every $P_i$ is empty, the latter probability can be one.
\end{theorem}
\begin{proof}
Fix a scheme and let the simultaneous event have probability $p>2^{-\ell}$. Write $h$ for the entropy vector conditional on this event. Then $h(A_i\mid P_i)\le\ell R_i$. All qualified sets retain perfect reconstruction. For each unqualified $U$ the original joint law on $(S,X_U)$ is the product of the uniform prior and the marginal on $X_U$. The relative entropy of the conditioned joint law with respect to this product is at most $\log(1/p)$ by data processing, and at least $\ell-h(S\mid U)$ by the chain rule. Hence $h(S\mid U)\ge d=\ell+\log p>0$.

Apply the principal extension of Mat\'u\v{s} \cite[Theorem 2]{Mat} on the secret of weight $d$ as in \cite[formula (16)]{Peng}. It preserves the old vector and gives a coordinate $S'$ with $h(S'\mid C)=\min(d,h(S\mid C))$ on every old set $C$. Keep $S'$ as secret, delete $S$ and divide by $d$. This almost-entropic vector satisfies all perfect sharing equations and retains the conditional share costs $h(A_i\mid P_i)/d$. Thus $\ell R/d\in\mathcal R$, and $d/\ell\le t(R)$. For smaller $p$ the bound is immediate. Closedness gives $t(R)<1$ outside the region.

For the reverse direction choose a normalized almost-entropic vector $h$ satisfying the sharing equations with $h(A_i\mid P_i)\le R_i+\delta/8$ for every $i$. By \cite[Theorem 1.1]{Peng}, for every sufficiently large $\ell$ a single perfect scheme has
\[
 \log|\supp X_C|\le \ell(h(C)+\delta/8)
\]
for every group $C$. For each $i$ list the full conditional support when it fits and use an empty list otherwise. There are at most
$2^{\ell(h(A_i\cup P_i)+\delta/8-R_i-\delta)}$
values of the side information with oversized support. Moreover the same realization has $\Pr\{X_{P_i}=x\}\le 2^{-\ell(h(P_i)-\delta/8)}$ for every $x$. Multiplication gives failure probability at most $2^{-5\ell\delta/8}$ per pair. A union bound suffices. For empty side information the support bound alone gives the assertion.
\end{proof}

The theorem allows a vanishing probability of storage success in defining the rate region, provided its negative logarithm is sublinear and one takes the closure of the rates. In the other direction, a scheme with small storage on average might concentrate the cost on a few outcomes. Proposition~\ref{mom} rules out a large mass on short conditional lists for each individual scheme in Theorem~\ref{main}. For example, lists of size at most $M^{(1-\theta)F_k(|A|)}$ capture probability at most $M^{-\theta}$ even after the secret is fixed, for $0\le\theta\le1$.

\section{Scalar linear, one-bit and amortized costs}\label{sec:models}
A monotone span program assigns each row of a matrix over a field to one participant. A set qualifies precisely if its rows span a specified nonzero target. For a scalar linear sharing over a finite field the secret is one field element and randomness consists of independent uniform field elements. Every share coordinate gives one row. A linear functional of the input is determined by observed rows precisely when it vanishes on their kernel. Otherwise it is uniform given those rows. This explains the correspondence with scalar linear sharing and the units of cost.

\begin{proof}[Proof of Theorem~\ref{main}, part 3]
By Nir \cite[Lemma 7.9]{Nir}, over the union of all fields at most $2^{C d^2n}$ access structures on $n$ participants have a span program of at most $d$ rows, for $2\le d\le2^n$ and an absolute $C$. Apply Lemma~\ref{packing} to the maximizers used above. Taking $d=\lfloor 2^{(n-4L)/2}/n^4\rfloor$ gives $C d^2 n<\lfloor2^{n-4L}/n^5\rfloor$ for large $n$. At least one extension has the required cost. In fact the fraction failing this bound among the independently chosen middle-layer completions tends to zero.
\end{proof}

\begin{cor}[Full scalar exponent with symmetry]\label{separation}
There are cyclically invariant self-dual access structures on all sufficiently large odd $n$ whose scalar span-program cost has exponent $1/2$ simultaneously over all finite fields. They have $D(f)\le 2^{-\Omega(n\log\log n/\log n)}$ and satisfy \eqref{profile} with $k=\lfloor n/\log n\rfloor$. On $n=2^r+1$ the same conclusions hold with triple transitivity. For each fixed $\eta>0$ and each sufficiently small fixed $\xi>0$ we may alternatively require scalar exponent at least $1/2-\xi$, disagreement at most $2^{-\Omega_{\eta,\xi}(n)}$ and the conclusion of Corollary~\ref{all} for $0<\eta<1/2$.
\end{cor}
\begin{proof}
In the first case $L=o(n)$, and Nir \cite[Theorem 1.1]{Nir} gives at most $n(2^{\lceil n/2\rceil-1}+1)$ total field elements. In the second take $k=\lfloor cn\rfloor$ with $c<\min(1/4096,\eta/130)$ and $2c\log(e/c)<\xi$.
\end{proof}

For the one-bit comparison, work over the binary field in the scalar lower bound. Nir \cite[Theorem 1.5]{Nir} gives unrestricted total binary length at most $2^{0.494n+o(n)}$. Zyskind \cite[Theorem 1.1]{Zys} reports the stronger $(9/7)^n2^{o(n)}$ for the same one-bit model. Either comparison already gives exponential separation on the first family in Corollary~\ref{separation}. These are bounds on fixed binary lengths with no charge for the public description or computation. The second comparison uses the cited preprint. No part of the entropy transfer uses either one-bit upper bound.

In an amortized scheme one divides by the number of secret bits, which may tend to infinity. The entropy lower bounds apply unchanged under this normalization. In a multilinear scheme one may also increase the dimension of the secret vector over the field. The scalar counting argument does not give the same normalized lower bound for such vector secrets. See \cite[Corollary 1.9]{Nir} for the distinction.

\section{Stability under changes of the access rule}\label{sec:stable}

How many decisions have to change before a cheap representation becomes possible? We show that a rule can be close to majority even on small affine subspaces and still have a large neighborhood of high entropy cost. Neither the neighboring rules nor their schemes need respect the symmetries.

Write $\operatorname{dist}(f,g)=2^{-n}\#\{x:f(x)\ne g(x)\}$.
Regard Boolean words also as points of $\mathbb F_2^n$.

\begin{theorem}[A neighborhood of high conditional entropy]\label{robust}
Use the parameters and group in Theorem~\ref{main}. Fix any family $\mathcal D$ of at most $\exp(2^{2L})$ probability measures on the cube with largest atom at most $2^{-12L}$. One can choose the rule in that theorem so that
\begin{equation}\label{probes}
 \Pr_\nu\{f\ne\M\}\le 2^{-3L}\qquad(\nu\in\mathcal D),
\end{equation}
and so that the following hold for \emph{every} increasing access rule $g$ with $\operatorname{dist}(g,f)\le 2^{-36L}$.
\begin{enumerate}
\item For disjoint $P,A$ with $1\le |A|$ and $|P|+|A|\le k$, the bounds \eqref{profile} and \eqref{gapineq}, the signed inequality of Theorem~\ref{linear} and the conditional moment bounds of Proposition~\ref{mom} hold for $g$, with $F_k$ unchanged. The weights may depend on $g$. The bound \eqref{profile} holds also on every positive-probability fiber $X_P=x_P$.
\item Every scalar span program for $g$ over any field has at least $2^{(n-4L)/2-O(\log n)}$ rows.
\end{enumerate}
One may include in $\mathcal D$ the uniform laws of all affine subspaces of dimension at least $12L$.
\end{theorem}

\begin{proof}
Keep the random marking, labeling and isolation test of Lemma~\ref{packing} on layer $m$. For $|P|\le k$ the number of candidate completions before the goodness test is
\[
    \binom{n-|P|-|B|}{m-|P|}\ge 2^{n-6k}/(n+1).
\]
The lower index differs from the middle by at most $k+1$, and adjacent ratios in this range are at least $1/2$. At least half are good. Indeed choose a uniform completion and expose all but $128k$ of the randomly added elements in random order. Conditional on that exposure the original good-completion argument applies. Obtain as before an independent subcollection of size at least
\[
          \frac{2^{n-6k}}{2(n+1)|K|V_{8k}} .
\]
Each success probability is at least $2^{-17L}/2$. Their sum is at least $2^{n-28L}$, using $k\ge4\lceil\log n\rceil$ and $n/k\ge4096$. By the lower Chernoff bound, simultaneously for all these pairs there are at least $2^{n-29L}$ successes with probability tending to one. Indeed the probability of fewer than half the mean is at most the exponential of minus one eighth the mean, and there are at most $3^n$ demands. For the other conditioning sets retain the original guarantee. In each subcollection the realized faces are disjoint.

Independently mark words of weight $d=(n-1)/2$ with probability $p'=2^{-4L}$. Use only good words outside the radius-$4k$ neighborhoods of the first centers and their images. By Lemma~\ref{packing} these exclusions discard $o(1)$ of the layer on the original successful event. Discard also a new mark if its orbit is within $4k$ of another new mark, counting two marks on the same orbit as a conflict. Conditional on the first construction the expected number lost to conflicts is at most
\[
             \binom nd p'\, |K|V_{4k}p'=o\left(\binom nd p'\right)
\]
since $V_{4k}\le 2^{4L-8k}$. Concentration of the eligible mark count and Markov's inequality for conflicts leave at least $\binom nd p'/2$ choices with probability tending to one. Use any $J=\lfloor 2^{n-4L}/n^5\rfloor$ of them. The free bits and their complements affect only the corresponding orbit points as before.

For a fixed test law $\nu$, give a candidate first center $c$ weight
$w_c=\nu(\{x:\operatorname{dist}_{\rm Ham}(x,Kc)\le4k\})$,
using Hamming distance to the orbit. Give each candidate middle center weight $\nu(Kc)$. Count \emph{all} marks with their weights before exclusions. The resulting independent sum $Z$ dominates the disagreement probability for every completion. For first centers the sum of weights is at most $|K|V_{4k}$ by interchanging the sums. For the second it is at most $|K|$. Consequently
\[
 \E Z\le 2^{-16L}|K|V_{4k}+2^{-4L}|K|=o(2^{-3L}),
 \qquad \max w_c\le |K|V_{4k}2^{-12L}\le 2^{-7L}.
\]
For independent nonnegative summands bounded by $u=2^{-7L}$, the chord bound gives $\E\exp(Z/u)\le\exp((e-1)\E Z/u)$. Hence the probability of exceeding $2^{-3L}$ is at most $\exp(-2^{4L}/2)$, sufficient for the entire family. There are at most $2^{n^2+n}$ affine subspaces. All required events can thus hold together, including the original bound on the number of first marks, which has probability at least one half.

Each change spoils at most one of the disjoint witnesses for any fixed demand. Every neighbor in the stated ball therefore still has a witnessing face for each $|P|\le k$, $1\le |B|\le k$, $P\cap B=\varnothing$. In particular every set of size at most $k$ is unqualified by taking it as $P$ with a spare singleton $B$. Apply the proofs of \eqref{local}, \eqref{signed} and \eqref{moment} with these surviving faces. For the fiber assertion fix $X_P=x_P$ at the outset. For each current set $R$ of previously chosen parties together with $P$, choose a surviving witness $C\supseteq R$. Its unqualified status makes the conditional secret law at every supported $X_C$ unchanged. In \eqref{local} average those conditional schemes using the law of $X_C$ given $X_P=x_P$. This bounds the maximum of $H(X_i\mid X_R,X_P=x_P)$ over the current block from below by $\sigma_{|B|}H(S)$. Uniformizing the secret prior preserves the joint law of $X_{P\cup A}$, since that set too is unqualified. The conditional chain rule on the fixed fiber gives \eqref{profile}, including equality at each supported secret value.

Finally, a ball of the stated radius around any Boolean table contains at most $2^{(n+1)2^{n-36L}+1}$ tables, by listing the changed positions. Multiply by Nir's count $2^{C d_0^2 n}$ with $d_0=\lfloor2^{(n-4L)/2}/n^4\rfloor$. The product is smaller than $2^J$ for large $n$. Choose a completion outside every ball about a rule with such a small span program.
\end{proof}

\begin{cor}[Almost all coordinates may be fixed]\label{stealth}
Take $k=\lfloor n/(\log n)^2\rfloor$ and $L=k\log(en/k)$. For all sufficiently large odd $n$ there is a cyclically invariant self-dual rule whose uniform conditional disagreement with majority after any consistent binary linear observations leaving at least $12L=o(n)$ free dimensions is at most $2^{-3L}$. This includes individual leaves of adaptive parity decision trees of depth at most $n-\lceil12L\rceil$. Yet throughout a ball of relative radius $2^{-36L}=2^{-o(n)}$ every monotone access rule has scalar exponent $1/2$, and in every perfect scheme with finite secret support,
\[
 H(X_A\mid X_P=x_P,S=s)
 \ \ge\ n^{(1/2-o(1))\log\log n}\log|\supp S|
\]
for all $|P|\le k/2$, all disjoint groups $A$ of any fixed positive density, and all supported conditioning values.
\end{cor}
\begin{proof}
A consistent transcript specifies an affine space. Use just $\lfloor k/2\rfloor$ of the new shares and apply \cite[Theorem 1]{BCCLM} to orders at least $\lfloor k/4\rfloor$ in $F_k$. The logarithm of $k$ is $(1-o(1))\log n$. The scalar upper bound is \cite[Theorem 1.1]{Nir}.
\end{proof}

The fiber assertion allows the choice of $A$ to depend on $X_P$ and independent randomness. The comparison \eqref{probes} concerns the original rule. The ball assertion concerns representation of each neighboring rule on all coalitions. A randomized mixture of rules each below the scalar row threshold also has average disagreement greater than the ball radius, by conditioning on the rule.

\section{How close can a universal restriction be to majority?}
The preceding argument forces many simultaneous restrictions. If the aim is to preserve the complexity of one large rule, the loss in the number of parties can be sublinear. The following estimate gives the optimal exponential scale of the resulting disagreement. Here a restriction fixes some coordinates to one and others to zero, leaving the displayed variables free.

\begin{theorem}[Embedding one rule]\label{embed}
Let $G,n$ satisfy the group and parity hypotheses of Theorem~\ref{main}. Suppose $3\le j<n$, $h=\lfloor(n-j)/2\rfloor\ge 20\sqrt{n\ln n}$, and put $d=(n-1)/2$. Write
\[
 p(t)=\binom{d}{t}\big/\binom{n}{t}.
\]
For every $j$-party rule $g$ there exists a self-dual $G$-invariant rule $f$ containing $g$ as a restriction and satisfying $D(f)\le 2j|G|p(h+1)$. For some $g$ every such extension has $D(f)\ge p(h+1)$, even without invariance. If every party must be relevant, the lower bound holds with $p(h+2)$ for $j\ge4$.
\end{theorem}

\begin{proof}
Choose disjoint marker sets $U,V$ of sizes $h,n-j-h$. They may be chosen so that for every nonidentity $a\in G$ all four intersections of one of $U,V$ with one of $aU,aV$ are nonempty. To see this, first assign each point independently one of two colors with probability $h/(2n)$ each, leaving other points blank. On the moved points of $a$ select disjoint directed edges $(i,ai)$ by taking a matching in every cycle. There are at least $(n-2)/3$ such edges. Any one ordered color pair is absent with probability at most
\[
                 \exp\{-(n-2)h^2/(12n^2)\}.
\]
Sum over $4|G|$ possibilities. Both color sizes are at most $h$ with probability tending to one by the binomial tail bound. Enlarge them disjointly to their required sizes. All intersections persist.

In the face where $U$ is present and $V$ is absent, specify $g$ on the remaining $j$ coordinates. Translate and complement as in Lemma~\ref{packing}. Distinct translated faces, including the complementary ones, have no comparable pair by the four intersections. The two orientations of a single face are incomparable by nonemptiness of $U,V$. Extend by the same monotone closure and majority rule. On any lower layer, a disagreement contains a translate of $U$ or $V$ and at least one of its free points. There are at most $2j|G|$ choices of a marker with a distinguished free point. Each contains at least $h+1$ points, so its inclusion probability is at most $p(h+1)$. The upper layers are identical by self-duality.

For the converse take $g(x)=x_1$. If a restriction fixes $u$ ones and $v$ zeros, the extension has a qualified set of size $u+1$ and, by self-duality, one of size $v+1$. At least one has size at most $h+1\le d$. All its supersets on layer $d$ disagree with majority. Their fraction is at least $p(h+1)$. For $j\ge4$ use instead
$g(x)=x_1\vee(x_2\wedge\cdots\wedge x_j)$.
Now there is a qualified singleton and an unqualified $(j-2)$-set on the free coordinates. Hence the smaller of $u+1$ and $v+2$ works, and it is at most $h+2\le d$.
\end{proof}

\begin{cor}[Preservation of the worst exponent]\label{exp}
For every sufficiently large odd $n$ one can retain the maximum-share lower bound $\sigma_{n-O(\sqrt{n\ln n})}$ on a cyclically invariant self-dual rule with $D(f)\le 2^{-\Omega(\sqrt{n\ln n})}$. The same transfer applies to any particular rule on the free coordinates. In particular the limsup exponential rate of worst maximum-share entropy is unchanged by requiring cyclic invariance, self-duality and $D(f)\le 2^{-\sqrt{n\ln n}}$ on odd orders. This last conclusion also holds for worst one-bit total fixed length.
\end{cor}
\begin{proof}
Condition on the shares of the marker fixed to one. Its law is independent of the secret. The argument of \eqref{local} transfers the entropy bound. For fixed one-bit lengths one can condition on any marker value of positive probability and retain the old alphabets on the free coordinates. Also $p(t)\le 2^{-t}$. For every large $j$ choose an odd $n=j+O(\sqrt{j\ln j})$ with $h\ge20\sqrt{n\ln n}$ and apply Theorem~\ref{embed} to a worst rule. Dividing logarithms by $n$ instead of $j$ changes the rate by a factor tending to one. The reverse comparison is inclusion.
\end{proof}

The two constructions serve different purposes. Theorem~\ref{embed} preserves one nearly full-size restriction. Theorem~\ref{main} sums lower bounds at different orders inside every small coalition, even with a prescribed group of preceding observations. A question suggested by the latter is whether one can confine all the departures from majority to the two middle layers and still force superpolynomial joint entropy for every group of a fixed positive density.

\end{document}